\documentclass[11pt,letterpaper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=6.16in,textheight=8.94in,top=1.06in,headheight=15pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{newtxtext,newtxmath}
\usepackage[scaled=.91]{inconsolata}
\usepackage{microtype,booktabs,enumitem,xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{16344C}
\definecolor{accent}{HTML}{006763}
\usepackage[colorlinks,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={A Uniform Lower Bound for Digit Changes of π in Every Integer Base},
  pdfauthor={Mick Darling},pdfsubject={Diophantine approximation and digit changes}]{hyperref}
\pdftrailerid{}
\titleformat{\section}{\Large\bfseries\color{ink}}{\color{accent}\thesection}{.6em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection}{.55em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt}{7pt}
\titlespacing*{\subsection}{0pt}{9pt plus 2pt}{4pt}
\setlist[enumerate]{leftmargin=1.8em,topsep=4pt,itemsep=4pt,parsep=0pt}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{thmD}{Theorem D}
\newtheorem*{thmC}{Theorem C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\eps}{\varepsilon}\newcommand{\ii}{\mathrm i}

\newcommand{\lean}[1]{\texttt{\detokenize{#1}}}
\newcommand{\topic}[1]{\par\smallskip\noindent\textbf{\color{ink}#1.}\enspace}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\e}{\mathrm e}
\newcommand{\pg}{\clearpage}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{23}{26}\selectfont\bfseries\color{ink} A Uniform Lower Bound for Digit Changes\\
of $\pi$ in Every Integer Base\par}
\vspace{9pt}
{\large Mick Darling}\quad\textperiodcentered\quad Dollhouse Research\\[3pt]
{\small\href{https://orcid.org/0009-0008-7116-1393}{ORCID 0009-0008-7116-1393}\quad\textperiodcentered\quad 16 December 2026}
\end{center}
\noindent{\color{accent}\rule{\linewidth}{.7pt}}
\begin{list}{}{\leftmargin=1.25em\rightmargin=1.25em\topsep=5pt}
\item\small
\textbf{\color{ink}Abstract.}
Yin-Kai Yu proved that the number of adjacent digit changes of $\pi$ in each fixed base grows faster than $\log N$. We give a lower bound of order $(\log N)^{5/4}/(\log\log N)^{3/4}$ with one constant and one threshold for all integer bases $b\ge 2$. A basis exchange in the interpolation argument replaces a product of earlier weights by a bound on successive ratios. This yields a finite exclusion theorem for partly smooth denominators and an explicit count of exceptionally close reduced rationals. We deduce quantitative bounds for digit counts, distance from two aligned block templates and the deficit in a lacunary exponential sum. The main results are formalized in Lean 4.
\end{list}
\section{Digit changes}
For $n\ge0$ write $d_n=\floor{b^{n+1}\pi}\bmod b$. We count changes \emph{inside} the first $N$ fractional places, putting
\[
 D_b(\pi,N)=\#\{n\ge0:n+1<N,\ d_n\ne d_{n+1}\},\qquad J=\floor{\log_2 N}.
\]
Logs without a subscript are natural, and $x_+=\max(x,0)$.
\begin{thmD}[Finite and simultaneous bounds]
For integers $a\ge5$, $b\ge2$ and $N\ge1$, put $h=2^a\ge32$. Then, with $m,\ell$ as in \eqref{params},
\begin{equation}\label{finite}
 D_b(\pi,N)\ \ge\ \floor{h/9}\,(J-m\ell)_+ .
\end{equation}
There are absolute constants $c>0$ and $N_0$ such that
\begin{equation}\label{uniform}
 \forall N\ge N_0\quad\forall b\ge2\qquad
 D_b(\pi,N)\ge c F(N),\qquad F(N)=\frac{(\log N)^{5/4}}{(\log\log N)^{3/4}} .
\end{equation}
\end{thmD}
\topic{Earlier results}
Yin-Kai Yu established $D_b(\pi,N)/\log N\to\infty$ for each fixed $b$, including the corresponding constant-digit and binary conclusions \cite[Cor.~1.4]{yu1} (3 December 2026). His boundary convention changes the count by at most one. He also proved the qualitative Hamming result for the same two-template class \cite[Thm.~1.4 and Cor.~1.5]{yu2} (7 December 2026). Both papers have Lean companions. To our knowledge (as of 16 December 2026), the rate in \eqref{uniform} with simultaneous uniformity in $b$ is new.
\topic{Further bounds}
Theorem C excludes $m$ written approximants with $q=cb^n$, $c\le q^\delta$ and error at most $q^{-(1+\delta+1/h)}$ when their log weights are sufficiently separated. At $\delta=1$, with exponent $2+1/h$, we count $O(h^5\log^3(2h))$ reduced rational values, without bounding the last exceptional denominator. Disagreements with any one digit, including nonzero digits and both binary counts, are $\gg F(N)$. The two-template distance is $\gg_k F(N)$ uniformly in $b$. For fixed $b$ and nonzero integer $m'$ the deficit $N-|\sum_{n<N}\e(m'b^n\pi)|$ is $\gg_{b,m'}F(N)$, where $\e(x)=\exp(2\pi\ii x)$. The guaranteed additive saving is $o(N)$. It implies neither equidistribution nor normality.
\pg
\section{The finite approximation theorem}
Take $a\in\N=\{0,1,\ldots\}$. The following parameters depend only on $a$.
\begin{equation}\label{params}
\begin{aligned}
 h&=2^a,\quad u=1/h,\quad W=64h,\quad t=1/W,\quad m=100(a+6)W^2,\\
 \sigma&=\frac{1}{100(m+1)},\qquad
 M=2(m+2)^{m+2}\left(1+\frac{m+2}{\sigma}\right)^{m+2},\\
 T&=2^{2m+4}M+W^{10},\qquad \ell=\ceil{\log_2(8T)} .
\end{aligned}
\end{equation}
Write $x(q)=\ceil{\log q}$. For fixed $b\ge2$ and $0\le\delta\le1$ call a written pair $(p,q)\in\Z\times\N$ exceptional if
\begin{equation}\label{exceptional}
 q=cb^n\ge2,\quad n,c\in\N,\quad 1\le c\le q^\delta,\qquad
 \left|\pi-\frac pq\right|\le q^{-\nu},\quad \nu=1+\delta+u .
\end{equation}
Here $c$ denotes a cofactor. It need not be prime to $b$.
\begin{thmC}[Quantitative partly smooth exclusion]
For each $a$, each integer $b\ge2$ and each real $\delta\in[0,1]$, no $m$ exceptional pairs satisfy
\begin{equation}\label{chain}
 x_1>T,\qquad x_{i+1}>T x_i\quad(1\le i<m),\qquad x_i=x(q_i).
\end{equation}
\end{thmC}
The base and $\delta$ are common to the tuple. The cofactors can vary, and there is no hypothesis of reduction or distinct rational values. The endpoints allow pure powers at $\delta=0$ and arbitrary denominators at $\delta=1$ by setting $n=0$. In the latter case we obtain the following bound, proved in Section~\ref{counting}.
\begin{corollary}[Ordinary exceptions]\label{ordinary}
For every $a$, the set of rational numbers with reduced denominator $q\ge2$ and $|\pi-p/q|\le q^{-(2+1/h)}$ is finite. Its size is at most
\[
 (18+400\cdot409600^2)\,12^3\,h^5\log^3(2h).
\]
\end{corollary}
\topic{Why the separation hypothesis matters}
In the earlier interpolation proof \cite[Section 2]{oai} and the partly smooth adaptation \cite{same}, the positive weights must satisfy $x_i>L\prod_{j<i}x_j$ for a fixed factor $L\ge1$. For $s_i=\log_2 x_i$ this requires
\[
 s_i>\log_2 L+\sum_{j<i}s_j .
\]
Once $s_1>0$, the partial sums more than double at each step. Even the interval $[X,X^{3/2}]$ cannot supply three weights for $X>1$, though it contains arbitrarily many fixed-ratio steps as $X$ grows. Tracking the constants in this selection gives no bound of the required order on occupied scales. The old finite exclusion for the lemniscate period $\Omega$ \cite{omega} likewise used products and distinct rational values.

With \eqref{chain} it suffices to add a fixed stride $\ell$ to the dyadic index of $\log_b q$. We explain first why the determinant proof permits this change. Then we count the exceptional indices and use the others to force changes of digits.
\pg
\section{Basis exchange in the interpolation argument}
In the rigidity step one compares products over bases of a normal space. The comparison is available for \emph{every pair} of bases. This freedom lets us change one basis before applying the inequality. The underlying basis extension is standard linear algebra.
\begin{lemma}[Basis exchange]\label{exchange}
Let $(u_i)_{0\le i<n}$ and $(v_i)_{0\le i<n}$ span the same vector space over a field and agree at all positive indices. Suppose $M,R\ge1$, the weights $w_i$ and costs $\kappa_i$ are positive, $\kappa_i\le Rw_i$, and
\[
 w_{i+1}>MR^n w_i\qquad(0\le i<n-1).
\]
Write $w(A)=\prod_{i\in A}w_i$. Assume that for every index set $A$ giving a basis in the first family and every $B$ giving a basis in the second,
\begin{equation}\label{cmp}
 w(A)\le M\prod_{j\in B}\kappa_j .
\end{equation}
If $A\ne B$, then the largest index in $A\triangle B$ cannot belong to $A$. For identical families the basis index set is unique.
\end{lemma}
\begin{proof}
Suppose this largest index is $i\in A\setminus B$. Equal sizes force $i>0$. The index $i$ together with the indices of $B$ above $i$ gives independent vectors in the first family, hence in the second. Extend this set to a second-family basis inside $B\cup\{i\}$, which spans. Exactly one member $j$ of $B$ is lost. Since every larger member was retained, $j<i$. The new basis $C$ satisfies
\[
 w(C)=w(B)\frac{w_i}{w_j}>MR^n w(B)\ge M\prod_{j'\in B}\kappa_{j'} .
\]
If $0\notin C$, take $A'=C$. Otherwise drop $0$ from $C$. The remaining vectors are independent in the first family. Complete them by one vector there to get $A'$. Its new factor is at least $w_0$, the smallest weight. Thus $w(A')\ge w(C)$ in either case, contradicting \eqref{cmp} for $A',B$. For identical families we may reverse the roles of any two bases.
\end{proof}
\topic{What the lemma uses}
For a comparison available only at $A,B$, the last step would fail. Nor do large ratios order arbitrary equal-size subsets by their last difference. With $w_i=L^i$ the products for $\{0,3\}$ and $\{1,2\}$ agree for every $L>0$.
\topic{The two applications}
In the logarithmic normal quotient the coordinate frame and the moving frame have identical positive vectors. Before projection the latter replaces $e_0$ by $Ye_0+\sum_{i>0}e_i$, with $Y\ne0$. The persistent component comparison \eqref{cmp} holds for all coordinate and moving normal bases. Lemma~\ref{exchange} supplies exactly the oriented exclusion needed for logarithmic rigidity. On the ordinary fibre we restrict to positive indices and the two families coincide. The ratio bound survives restriction since $R\ge1$, and uniqueness supplies ordinary rigidity. Both applications are over the relevant residue field. We have used no ordering of the field, only of the real weights.
\pg
\section{From rigidity to a nonzero minor}
\topic{Location of the change}
We extend the range of inputs to OpenAI's interpolation proof \cite[Thm.~2.1]{oai} by rerunning it with a different sufficient condition. The original product test implies inequalities for arbitrary subsets. We retain that route for existing callers and pass the ratio test as an alternative. Only the two rigidity arguments need the basis conclusion of Lemma~\ref{exchange}. Their outputs still give the same weighted curve inequality and hence the same interpolation conclusion.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}\renewcommand\arraystretch{1.16}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrl@{}}
\toprule
\textbf{OAI017 module} & \textbf{Lines} & \textbf{Role of the alternative}\\
\midrule
\lean{AdmissibleParameters}& $+11/-3$ & Product growth or \lean{Ratio}\\
\lean{AdmissibleCurveWeights}& $+17/-8$ & Transfer to curve weights\\
\lean{CurveInequalityIntrinsic}& $+3/-2$ & Admit either input\\
\lean{CurveInequality}& $+16/-6$ & Restrict to positive indices on fibres\\
\lean{CurveFieldRigidity}& $+6/-4$ & Pass both alternatives to components\\
\lean{CurveComponentRigidity}& $+21/-5$ & Logarithmic branch, \lean{frameExchange}\\
\lean{WeightedCurveRigidity}& $+9/-6$ & Pass the ordinary comparison\\
\lean{OrdinaryComponentRigidity}& $+15/-6$ & Fibre branch, \lean{ordinaryExchange}\\
\midrule
\textbf{Eight files} & $+98/-40$ & \lean{718ba36} to \lean{ebcafab}\\
\bottomrule
\end{tabular*}
\end{center}
\noindent The baseline already includes the same-base and partly smooth patches. The common prefix is \lean{OAI.NumberTheory.PiExponent}. The first and last modules lie in \lean{Approximation} and the others in \lean{Geometry}. The independent linear algebra and new finite data are outside this subtree.

\subsection{Proof of Theorem C}
Fix a tuple as in \eqref{exceptional}--\eqref{chain}. Put $U=1-\delta$, $x_*=\min_i x_i$, and use
\[
\begin{aligned}
 \theta&=1-t,& A&=1-t/2-2t^2,& B&=1-t/2-t^2,& C&=1+t/2,\\
 \rho&=t^2,& F_0&=16/t^2,& X&=A(1-\rho),& K&=\floor{C^m}.
\end{aligned}
\]
The degree weights and jet costs for indices $0,\dots,m$ are
\[
 w_0=B^{-m},\quad \kappa_0=2K\theta^m w_0,\qquad
 w_i=x_i,\quad\kappa_i=x_i/\theta\quad(i>0).
\]
Set $\tau=UB+(1-U)\theta-2t^2$. Since $0<t\le1/64$, direct multiplication gives
\[
 \tfrac12<\theta<A<B<1,\quad CB\le1-t^2,\quad C\theta\le1-t/2,\quad
 \frac{C\theta}{B}\ge1+\frac{t^2}{2},\quad \frac BA\ge1+t^2 .
\]
In particular $\kappa_i\le2w_i$, $1\le w_0\le2^m$, and \eqref{chain} gives $w_{i+1}>M2^{m+1}w_i$ even at $i=0$. Thus Lemma~\ref{exchange} applies with $R=2$ and $n=m+1$. All numerators are nonzero since $\pi>3$. Where the formal input asks for infinite sequences we repeat the last pair beyond the tuple. Only the first $m$ slots enter the growth tests, sums and centres.
\pg
\subsection{The determinant comparison at a fixed tuple}
We give the normalized inputs explicitly to separate the inherited estimates from the new parameter check. Use $\Lambda=\log4+4<6$. In the interpolation matrix of \cite{oai,same}, let $z_H$ be the log modulus of a nonzero full-row minor divided by the auxiliary degree parameter $H$ times the row count. Write $r_H\in[0,\theta]$ for the normalized row mean. Once the margins below hold, global interpolation gives such minors for cofinally large $H$. For any fixed $0\le s<B(1-2(m+1)KB^m)$ the partly smooth arithmetic bound and the analytic estimate on the \emph{same} minor give, for large $H$,
\begin{equation}\label{minor}
\begin{aligned}
 z_H&\ge -1+Us+(1-U)r_H-E_{\rm ar}-U/x_*,\\
 z_H&\le E_{\rm an}+o(1)+\max\{-\mathcal C_H,-\nu(X-r_H)\},\\
 \mathcal C_H&\longrightarrow \frac{\log 2}{4}\,\frac{\rho^2(B/A)^m}{2(m+1)} .
\end{aligned}
\end{equation}
Indeed $n_i\log b\ge U\log q_i$. In the arithmetic row expansion repeated labels annihilate a determinant summand. Counting available low-weight labels bounds their limiting fraction by $2(m+1)KB^m$. Factoring the resulting common power of $b$ yields the $Us$ term, with rounding loss $U/x_*$. The remaining share of the row mean must be retained. The inputs are \lean{eventually_partlySmooth_lower_bound} and \lean{LiteralAnalytic.analyticAggregate}, combined in \lean{TupleExclusion}. Their total fixed error is
\[
\begin{aligned}
 E_{\rm ar}+E_{\rm an}
 &=\frac{\nu}{F_0}+
 \left(\frac{\Lambda F_0m+2\log2}{\kappa_0}+\frac{100K}{w_0}\right)\\
 &\quad+\Lambda\sum_{i=1}^m\frac1{x_i}
 +\frac{\theta+\log4+\log(2K)+\nu+\log(200K)}{x_*}.
\end{aligned}
\]
\topic{Margins}
We have $2/\theta<F_0$, $m\le t^{-4}$ and $mt^2=100(a+6)\ge100\log(1/t)$. Applying $\log(1+y)\ge y/2$ for $0\le y\le1$ gives $C^m\ge2$ and
\[
 KB^m,\ K\theta^m\le t^{100},\qquad
 \kappa_0\ge(C\theta/B)^m\ge t^{-25},\qquad (B/A)^m\ge t^{-50}.
\]
The volume $K(w_0/\kappa_0)\theta^m$ is $1/2$. Both this and $K\theta^m$ remain below one after enlargement by $(1+3\sigma)^{m+1}<2$, and $(1+\sigma)\theta<1$. The collision limit exceeds two. The initial, dimension and weight errors are respectively at most
\[
 3t^2/16,\qquad (96t^{-6}+2)t^{25}+100t^{100},\qquad (14+8m)t^{10},
\]
each below $t^2/3$, using $1/x_*<t^{10}$ and $\log K\le m$. Since $2(m+1)KB^m<t^2$, choose $s=B(1-t^2)$. Then $Us+(1-U)\theta-U/x_*\ge\tau$. Expansion gives
\[
 \nu(A-\theta)-1+UB+(1-U)\theta=tu/2-(2\nu+U)t^2\ge25t^2.
\]
Replacing $A$ by $X$ and the weighted mean by $\tau$ costs at most $5t^2$. Thus on the Taylor branch of \eqref{minor}, using $r_H\le\theta$, the lower main term exceeds the upper by at least \[\nu X-1+Us-(\nu-1+U)r_H-U/x_*\ \ge\ \nu(X-\theta)-(1-\tau)\ \ge\ 20t^2.\]
On the collision branch the gap is at least $\mathcal C_H-1-U/x_*>1/2$ eventually. Both exceed the errors for large $H$. Choose $H$ beyond these thresholds with surjective interpolation matrix. Surjectivity gives a nonzero full-row minor, contradicting \eqref{minor}. This proves Theorem C.\hfill$\square$
\pg
\section{Counting scales and rational values}\label{counting}
The auxiliary degree in Section~4 was chosen after fixing all the approximants. Its size plays no role in what follows. We only need the integers $m,T,\ell$ in \eqref{params}.
\begin{proposition}[Marked scales]\label{marking}
Fix $a,b,\delta$ as in Theorem C. Mark every $j<\ell$ in $\N$, and mark any $j$ for which an exceptional written pair satisfies
\[
 b^{2^j}\le q\le b^{3\cdot2^j}.
\]
There are at most $m\ell$ marked indices.
\end{proposition}
\begin{proof}
If more than $m\ell$ are marked, take $m\ell+1$ of them in increasing order starting with position zero. Select positions $\ell,2\ell,\ldots,m\ell$. Each chosen index $j$ is at least $\ell$, so has a witness. For $P=2^j$ its weight satisfies
\[
 T<P\log b\le x(q)\le 3P\log b+1\le5P\log b .
\]
Indeed $P\ge8T$ and $\log b\ge\log2$. The index gaps are at least $\ell$, hence consecutive weight ratios are at least $2^\ell/5>T$. This contradicts Theorem C. The common factor $\log b$ cancels before any counting takes place.
\end{proof}
\topic{Size of the loss}
Write $A_0=100\cdot409600^2$. Then
\begin{equation}\label{loss}
 \ell\le100(a+6)m,\qquad m\ell\le A_0(a+6)^3h^4 .
\end{equation}
Indeed $m\le W^4$ gives $m+2\le W^5$ and $1+100(m+2)(m+1)\le W^{13}$. Thus $M\le W^{1+18(m+2)}$ and $8T\le W^{20m+43}\le W^{100m}$. Use $W=2^{a+6}$ and $m=409600(a+6)h^2$.
\begin{proof}[Proof of Corollary~\ref{ordinary}]
Use $b=2,\delta=1$. Work first in any finite subset of the rational values. For denominators below $2^{2h}$, in each dyadic interval $[Q,2Q)$ the values lie within $Q^{-2}$ of $\pi$ and are separated by at least $1/(4Q^2)$. This costs at most nine per interval, hence at most $18h$ in total.

For two distinct remaining values with $q\le q'$, the cross product gives
\[
 \frac1{qq'}\le 2q^{-2-u},\qquad q'\ge q^{1+u}/2\ge q^{1+u/2}.
\]
Group by $j=\floor{\log_2\log_2 q}$. Each group marks its index and has $\log q$ in $[2^j\log2,2^{j+1}\log2)$. Each successive increase in $\log q$ is at least $2^j(\log2)/(2h)$, so even the allowance $4h$ per group suffices. Thus every finite subset has size at most $18h+4hm\ell$. This implies finiteness, and \eqref{loss} with $a+6\le12\log(2h)$ gives the displayed constant.
\end{proof}
\topic{Paper deduction}
For $0<\eps\le1$, take the smallest dyadic $h\ge1/\eps$. Then $1/h\le\eps$ and $h<2/\eps$. The count at exponent $2+\eps$ is consequently $O(\eps^{-5}\log^3(2/\eps))$. The exported count is dyadic. Neither estimate locates the last exception.
\pg
\section{Proof of Theorem D}
\subsection{A change in each cell}
Mark with $\delta=u$. For each unmarked $j<J$, let $P=2^j=hr$ where $r=2^{j-a}$ is a positive integer since $j\ge\ell\ge a$. Use the first $\floor{h/9}$ consecutive disjoint cells of length $8r$ in $[P,2P)$, treating each cell as a set of \emph{left endpoints} of edges. Since $8r\floor{h/9}<P$, even the last right endpoint is below $2P\le N$.

Suppose a cell starting at $n$ contains no change. The fractional parts of $b^n\pi$ and $b^{n+1}\pi$ agree through $8r$ places. Taking the difference of the integer parts gives an integer $p$ with
\[
 q=(b-1)b^n,\qquad |q\pi-p|\le b^{-8r}.
\]
But $b^P\le q\le b^{3P}$, $b-1\le b^r\le q^u$ and $q^{2u}\le b^{6r}$. This is an exceptional pair for $\delta=u$, contrary to the choice of $j$. Each cell contributes a distinct changed edge. Proposition~\ref{marking} leaves at least $(J-m\ell)_+$ such bands, proving \eqref{finite}, also when $J=0$.

\subsection{Choosing the scale before the base}
We allow a fixed integer multiplier $s\ge1$ in the loss for later use. For fixed $a_0$ set
\[
 Q_s(a)=2s A_0(a+6)^3\,2^{4a},\qquad K_s=2s A_0\cdot16^3\cdot2^4\cdot32 .
\]
If $N\ge\max(16,2^{Q_s(a_0)})$, take the largest $a$ with $Q_s(a)\le J$. Then $a\ge a_0$, $2sm\ell\le J$, $h\le J$ and $J<Q_s(a+1)$. Put $L=\log N$. Since $L\le2J$, $J\le2L$ and $\log L\ge1$, the inequality $a\log2\le\log(2L)$ gives $a+7\le16\log L$. Hence
\[
 J\le2s A_0(16\log L)^3(2h)^4,\qquad
 F(N)^4=\frac{L^5}{(\log L)^3}\le K_s(hJ)^4 .
\]
In particular $F(N)\le(K_s+1)hJ$. For $s=1$ and $a_0=5$ we have $\floor{h/9}\ge h/18$ and $J-m\ell\ge J/2$. Inequality \eqref{finite} gives $D_b(\pi,N)\ge hJ/36$ for all $b$ at once. This proves \eqref{uniform}.\hfill$\square$

\topic{Conservative witnesses}
Reading the construction in \lean{Optimize} and \lean{Asymptotic} gives
\[
 N_0=2^{46830399250235392000000},\qquad
 c=\frac1{36(K_1+1)}=\frac1{2533274790395904000036}.
\]
The exported theorem is existential. These values illustrate the cost of the estimates. They give a threshold in prefix length, independent of the base, even though the locations of the exceptional scales are unknown.
\begin{corollary}[Digit counts]\label{digits}
For $N\ge N_0$ the number of digits differing from any given digit is at least $cF(N)/2$. This holds for nonzero digits and, separately, for each binary digit.
\end{corollary}
\noindent Each change touches a position differing from the given digit, and each such position meets at most two edges. In base two disagreement with one digit means occurrence of the other.\hfill$\square$
\pg
\section{Two aligned templates}
Fix an integer $k\ge2$. A stream $v$ has two templates if the aligned blocks of length $L=k^d$ at $0,L,2L,\ldots$ take at most two values for each $d\in\N$. The choices may vary with $d$. Put $H_N(v)=\#\{n<N:d_n\ne v_n\}$.
\begin{corollary}[Hamming distance]\label{templates}
If $h\ge1024k$, $N\ge1$ and $v$ has two templates, then
\[
 H_N(v)\ge\floor{h/(192k)}\big(J-(72k+3)m\ell\big)_+ .
\]
For each $k$ there are $c_k>0$ and $N_k$ such that, simultaneously for $N\ge N_k$ and $b\ge2$, the minimum of $H_N(v)$ over all such base-$b$ streams is at least $c_k F(N)$.
\end{corollary}
The minimum exists since the all-zero stream qualifies. The optimizer may change with $N$. This is Yu's comparison class \cite[Cor.~1.5]{yu2}. The finite bound allows $v$ to take any natural values. To extract a rate from Yu's test we round the cofactor exponent on a common finite grid.
\begin{lemma}[Yu's fifteen-block test {\cite[proof of Thm.~1.4]{yu2}}]\label{certificate}
In any binary word $z$ of length $15$ there are $A\ge0$ and
\[
 (x,y)\in\{(1,0),(2,0),(3,0),(1,2),(1,4),(6,0)\},\qquad g=x+y,\quad A+2g<15,
\]
such that $z_{A+j+g}+z_{A+j+x}=z_{A+j+y}+z_{A+j}$ for every $0\le j\le g$.
\end{lemma}
\begin{proof}
For completeness we give Yu's enumeration. Start with the empty word and extend each survivor by each possible bit. For each listed pair with $2g+1\le n$ test the displayed equalities at $A=n-1-2g$, where $n$ is the new length. Discard the word if all equalities hold for some pair. Every earlier ending has already been tested. The survivor counts from length zero through fifteen are
\[
 1,\ 2,\ 4,\ 6,\ 10,\ 14,\ 20,\ 20,\ 22,\ 24,\ 30,\ 24,\ 24,\ 16,\ 8,\ 0 .
\]
Kernel reduction verifies the empty list in \lean{Certificate.empty}.
\end{proof}
\begin{proof}[Proof of Corollary~\ref{templates}]
Mark for every $\delta=i/h$, $0\le i\le72k+2$, at a total cost of at most $(72k+3)m\ell$. On a remaining band $[P,2P)$ with $P=hr$ take the least power $L$ of $k$ with $L\ge12r$. Then $L\le12kr$. We can fit $\floor{h/(192k)}$ disjoint cells of length $16L$, each containing $15$ entire aligned blocks.

If a cell agrees with $v$, apply Lemma~\ref{certificate} to its block labels. The identities persist under either substitution of block values since both sides contain two terms. Write $n$ for the start of block $A$ and $Z=b^L$. Set $c=(Z^x-1)(Z^y+1)$ and $q=cb^n$. In the signed sum of the four shifts of $b^n\pi$ by $gL,xL,yL,0$, the first $g+1$ fractional blocks cancel. Hence $|q\pi-p|\le4b^{-(g+1)L}$ for an integer $p$.

Now $1\le c\le b^{gL+1}\le b^{(72k+1)r}$ and $b^P\le q\le b^{3P}$. Round $\log_q c$ up to the grid $i/h$, obtaining $\delta$ on our list. Then $c\le q^\delta$ and $4q^{\delta+u}\le4cb^{6r}\le b^{(g+1)L}$ since $L\ge12r$. This marks the band, a contradiction. Counting one error per cell proves the finite bound. Use Section~6 with $s=72k+3$ and $2^{a_0}\ge1024k$ to conclude.
\end{proof}
\pg
\section{An additive deficit for a lacunary sum}
\begin{corollary}\label{weyl}
Fix $b\ge2$ and $m'\in\Z\setminus\{0\}$. For some $c_{b,m'}>0$ and all sufficiently large $N$ depending on $b,m'$,
\[
 N-\left|\sum_{n=0}^{N-1}\e(m'b^n\pi)\right|\ge c_{b,m'} F(N).
\]
\end{corollary}
\begin{proof}
Put $z_n=\e(m'b^n\pi)$ and $d=|m'|(b-1)$. Write $\|x\|$ for distance to the nearest integer. For $\|db^n\pi\|\ge1/(2b)$ the ratio $z_{n+1}/z_n$ stays on a compact arc excluding $1$, so $|z_n+z_{n+1}|\le2-\eta_b$ for some $\eta_b>0$.

Choose $s=1$, $a_0=5+d$ in Section~6 and mark for $\delta=u$. For an unmarked $j<J$ we have $P=2^j=hr$ and $r\ge d$, since $P\ge8T>h^2$ and $h\ge d$. Use the same cells of $8r$ edges. If a cell starting at $n$ has no such ratio, then throughout it $\|db^{n+i}\pi\|<1/(2b)$. While this holds, multiplication by $b$ multiplies the distance by $b$. Iteration for $6r$ steps gives
\[
 \|db^n\pi\|\le b^{-6r},\qquad q=db^n\in[b^P,b^{3P}],\qquad d\le b^r\le q^u .
\]
This marks $j$ since $q^{2u}\le b^{6r}$. Thus there are at least $hJ/36$ edges with the stated loss. At least half have the same parity, so their pairs are disjoint. Sum the pair bounds and use the triangle inequality on the remaining terms to get a deficit at least $\eta_b hJ/72$. The comparison with $F(N)$ in Section~6 finishes the proof.
\end{proof}
This is an additive saving over the triangle inequality. The guaranteed amount is $o(N)$, compatible with normalized modulus tending to one. It gives no power saving in $N$, equidistribution or normality. For comparison, Yu's finite-prime input \cite[Thm.~1.2]{yu1} already implies a qualitative gain over $\log N$ here. Indeed a run of $L$ small distances starting at $n$ gives $\|db^n\pi\|\le b^{1-L}$. Fixed prime support forces $L=o(n)$. Cutting each sufficiently late dyadic band into any fixed number of cells and using the same parity argument proves that qualitative implication.

\section{Context and scope}
\topic{Ordinary approximation}
Earlier numerical bounds for the irrationality measure include Zeilberger--Zudilin \cite{zz} and Bai \cite{bai}. OpenAI's OAI017 \cite[Thm.~1.1]{oai} gives $\mu(\pi)=2$. For any $\nu>2$ this gives a constant $C_\nu>0$ with $|\pi-p/q|\ge C_\nu q^{-\nu}$ for all written fractions. Extending a run of length $L$ at $i$ by its constant digit forever gives a rational with denominator $(b-1)b^i$ and error at most $b^{-i-L}$. Hence $i+L\le\nu(i+1)+O_\nu(1)$ uniformly in $b$. Iterating gives a logarithmic bound. The example $\sum_{j\ge1}2^{-2^j}$ discussed in \cite{yu2} has exponent two and only $O(\log N)$ binary changes. The extra input here is the count for restricted denominators.
\pg
\subsection{Restricted approximation and related statistics}
Our same-base development of 2 December 2026 concerned powers of a common base and runs of zero or the maximal digit. The 5 December extensions and the partly smooth patch of 6 December led to the comparison tree of 9 December \cite{same}. Yu's second paper \cite{yu2}, on Hexagon on 5 December and arXiv on 7 December, also yields qualitative partly smooth approximation for fixed $b$ by retaining the primes dividing $b$. Our 8--9 December projects treated angles and the lemniscate period \cite{angles,omega}. In particular, finite tuple exclusion already occurs for $\Omega$. Section~3 explains the extra step required to count scales here. These dates describe records and carry no inference about dependence.

Krisman \cite{kr1,kr2} obtained related qualitative change and template conclusions for logarithms of rational numbers on 4 and 6 December. Anderson's manuscript of 11 December, committed on 12 December \cite{anderson}, gives $N(1-\mathcal D_N)/(\log N)^2\to\infty$ for extreme interval discrepancy of radix orbits including that of $\pi$. Its statistic varies the interval. Corollary~\ref{weyl} concerns one fixed Fourier frequency.

\subsection{Comparison with algebraic irrationals}
Roth \cite{roth} and Ridout \cite{ridout1,ridout2} give the classical approximation background. For a real algebraic irrational $\alpha$ of degree $d$, the quantitative result of Bugeaud and Evertse \cite[Thm.~3.1]{be} gives the digit-change lower bound
\[
 D_b(\alpha,N)\gg\frac{(\log N)^{3/2}}{\sqrt{\log\log N}\sqrt{\log(6d)}}
\]
with an absolute constant and an effective threshold depending on the number and base. The binary ones estimate of Bailey, Borwein, Crandall and Pomerance \cite{bbcp} concerns a different statistic. A single long run can contain many ones. See also Rivoal \cite{rivoal} for bit counts and restricted approximation, and Kaneko \cite{kan1,kan2} for polynomial change bounds under additional algebraic hypotheses. Recent preprints by Goel (10 December) and Moenius (14--16 December) \cite{goel,mo1,mo2} announce further algebraic estimates. These claims await independent scrutiny. None of the algebraic results applies to $\pi$.

\subsection{What the rate measures}
The loss in \eqref{loss} is a count of dyadic indices. One exceptional band could contain a large fraction of a particular prefix. In particular \eqref{uniform} gives no positive density of changes. For $b>2$ the lower bound on disagreements with each digit also leaves room for a digit to be absent. Corollary~\ref{templates} controls a minimum over a single prescribed class. The restriction to two aligned blocks at every $k$-power scale is used in the cancellation identity, and the proof gives no such quantitative conclusion for all words of linear factor complexity.

The exponent $5/4$ comes from balancing $h^4\log^3(2h)$ against $\log N$ before counting $h$ changes per usable band. Any improvement by this route must control the cost of exceptional scales or extract more information from the good ones.
\pg
\section{Methodology, tooling, and verification}
\topic{Research process}
Mick Darling directed the research at Dollhouse Research. The project used a multi-agent workflow across model families and platforms. OpenAI Codex CLI \lean{0.178.0-alpha.5}, configured with \lean{gpt-6.3-astra} at \lean{xhigh} reasoning effort, contributed to the mathematical argument, Lean formalization, literature review and drafting. Google Antigravity with Gemini 4 Neon (high) provided independent adversarial review of the proposed mathematics and blind cross-family audit no.~54 of the formalization. That audit covered the proof revision below. Its verdict does not certify this manuscript.

The portable DollhouseMCP ensembles supplied roles and a verification protocol. The \lean{diophantine-transcendence-referee} role focuses on determinant hypotheses and the scope of approximation bounds. The \lean{lean4-formalization-auditor} role and \lean{lean4-statement-and-axiom-audit} protocol check definitions, quantifiers and axiom dependencies. The \lean{research-claims-fact-checker} role checks attribution and limits on claims. A public account of the tooling is available at
\begin{center}
\small\url{https://dollhouseresearch.com/research/mathematical-tooling/}
\end{center}

\topic{Formal source}
The proof snapshot is identified independently of manuscript revisions. The companion contains the OAI017 sources, the same-base and partly smooth adaptations, and the subsequent eight-file change documented in Section~4. The three revisions are
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Proof revision & \lean{ebcafabfddff246feddae47d693f0f80ad5c7ef1}\\
Lean 4.34.1 & \lean{5045d0056413266e57c625dcd7c365b10e377c52}\\
Mathlib & \lean{d13f23b723b8a846827a245b89c10fc7d3f11612}\\
\bottomrule
\end{tabular}
\end{center}
\noindent The recorded build grouped 391 OAI modules in dependency order, with 196 direct imports and 490 separately compiled OAI dependencies. The grouping script encloses each body in a section, disambiguates private names in two files and qualifies one reference. A generated copy of \lean{TupleExclusion} imports the group. This was a grouped verification with cached dependencies. We make no claim of a separate complete file-by-file rebuild.

\topic{Evidence and limits}
The evidence for the formal results rests on the Lean 4.34.1 kernel, the audited source change and independent kernel replay. The inventory of 129 public theorems uses only subsets of \lean{[propext, Classical.choice, Quot.sound]}. Lean's \lean{leanchecker} replayed 26 modules. The finite binary certificate uses kernel reduction. From 393 roots, \lean{lean4export} 3.1.0 exported a dependency closure of 118,195 declarations. The independent Rust checker \lean{nanoda_bin} 0.4.33 accepted the closure with zero errors and exit status zero.

The ancillary files record the exact commands, source transformations, axiom reports and replay digests. AI confidence has no role in the correctness criterion. Kernel checking pertains to the formal statements. Their interpretation, the exposition, the priority assessment and the continuous reparametrization in Section~5 require separate mathematical review.
\pg
\section{Theorem-to-Lean declaration index}
The table gives module suffixes after \lean{PiExchangeComplexity} at \lean{ebcafab}. Declaration names are relative to \lean{PiExchange}. In particular, the public conclusions discharge the intermediate hypothesis \lean{Exclusion}. The tuple indices $1,\ldots,m$ in the paper correspond to \lean{Fin (dim a)} starting at zero. The parameter $T$ is \lean{D a}, whereas the change count is \lean{changes b N}.

\begin{center}
\small
\setlength{\tabcolsep}{3pt}\renewcommand\arraystretch{1.23}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
\textbf{Statement or step} & \textbf{Module} & \textbf{Declaration}\\
\midrule
Theorem D, \eqref{finite} & \lean{Conclusions} & \lean{theoremDFinite}\\
Theorem D, \eqref{uniform} & \lean{Conclusions} & \lean{theoremD}\\
Theorem C & \lean{Conclusions} & \lean{theoremC}\\
Corollary~\ref{ordinary} & \lean{Conclusions} & \lean{piOrdinaryFinite}, \lean{piOrdinaryCount}\\
Lemma~\ref{exchange} & \lean{ExchangeLemma} & \lean{frameExchange}, \lean{ordinaryExchange}\\
Consecutive gaps & \lean{Adjacent} & \lean{ratioOfAdjacent}, \lean{chainOfAdjacent}\\
Rigidity input & \lean{RatioRigidity} & \lean{mult_eq}, \lean{ratioData}, \lean{weightBudget}\\
Rational margins & \lean{Margins} & \lean{margins}, \lean{reserves}, \lean{sigma_margins}\\
Collision and jets & \lean{PreciseMargins} & \lean{collisionGrowth}, \lean{jetDecay}\\
Minimum weight & \lean{PreciseMargins} & \lean{reciprocalMargin}\\
Finite data & \lean{Data} & \lean{admissible}\\
Minor contradiction & \lean{TupleExclusion} & \lean{tupleExclusion}\\
Proposition~\ref{marking} & \lean{Conclusions} & \lean{piMarkingBound}\\
Selection & \lean{Marking} & \lean{selectSpaced}, \lean{markingBound}\\
Scale cost \eqref{loss} & \lean{Growth} & \lean{ell_bound}, \lean{loss_bound}\\
Rational packing & \lean{Ordinary} & \lean{ordinaryCount}, \lean{ordinaryPolynomial}\\
Ordinary count & \lean{Counting} & \lean{ordinaryFinite}, \lean{ordinaryLogBound}\\
Constant cells & \lean{DigitCounts} & \lean{agreement}, \lean{mark_of_constant}\\
Disjoint edges & \lean{DigitCounts} & \lean{cells}, \lean{finiteChanges}\\
Scale choice & \lean{Optimize} & \lean{optimize}\\
Uniform rate & \lean{Asymptotic} & \lean{digit_lower}\\
Corollary~\ref{digits}, edge count & \lean{DigitCounts} & \lean{different_lower}\\
Disagreements & \lean{Conclusions} & \lean{piOtherDigits}, \lean{piNonzeroDigits}\\
Both bits & \lean{Conclusions} & \lean{piBinaryDigits}\\
Corollary~\ref{templates}, finite & \lean{Conclusions} & \lean{piTemplateFinite}\\
Minimum distance & \lean{Conclusions} & \lean{piTemplates}\\
Template argument & \lean{Corollaries} & \lean{templateFinite}, \lean{templateSaving}\\
Lemma~\ref{certificate} & \lean{Certificate} & \lean{Certificate.empty}, \lean{Certificate.annihilator}\\
Corollary~\ref{weyl} & \lean{Conclusions} & \lean{piWeyl}\\
Phase argument & \lean{Weyl} & \lean{weylSaving}\\
\bottomrule
\end{tabular*}
\end{center}
\noindent The numerical witnesses in Section~6 are evaluations of choices in the proof. The continuous $\eps$ count and the qualitative comparison following Corollary~\ref{weyl} are deductions in the text, without separate exported declarations.
\pg
\begingroup
\small
\bibliographystyle{plain}
\bibliography{references}
\endgroup
\end{document}